\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cD}{\mathcal D}

\newcommand{\cB}{\mathcal B}

\newcommand{\one}{\mathbf 1}
\newcommand{\Vect}{\operatorname{span}}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={The Clifford and Stanley conjecture on bottom Schur functions},pdfauthor={Eren Ercan}}
\title[Bottom Schur functions]{The Clifford and Stanley conjecture\\ and dimensions of bottom Schur spaces}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\PP}{\mathscr P}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\newcommand{\vt}{v_j(n)}
\newcommand{\bt}{b_j(n)}
\hypersetup{pdftitle={The Clifford and Stanley conjecture and dimensions of bottom Schur spaces},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We prove Clifford and Stanley's basis conjecture for $2$-bottom Schur functions. We give corrected bases and dimension formulas at depths three and four. At every depth their family is independent, and for $j\ge3$ it first fails to span in size $j+1$. For $j=o(\sqrt n)$ the number of partitions with at most $j-1$ rows below the Durfee square gives the dimension up to vanishing relative error. We determine the first correction for $3\le j=o(n^{1/4})$ and the shifted Gumbel transition to full asymptotic dimension. Two consecutive power-sum degrees already recover the partition. The proofs compare power-sum degree with the order of vanishing when two alphabets coincide.
\end{abstract}
\maketitle
{\small\tableofcontents}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Depth & Conclusion & Result and proof\\\midrule
Two & Clifford and Stanley's basis conjecture & \hyperref[two]{A}, \hyperref[proof2]{\S\ref*{proof2}}\\
Three & Corrected basis and dimension in every size & \hyperref[three]{B}, \hyperref[proof3]{\S\ref*{proof3}}\\
Arbitrary & Independence and first failure of spanning & \hyperref[depth]{C}, \hyperref[jet]{\S\ref*{jet}}\\
Two & Recovery from characters on short cycle lists & \hyperref[recovery]{D}, \hyperref[recover]{\S\ref*{recover}}\\
$j=4$&A basis and the dimension for every $n$&\hyperref[dp:four]{E}, \hyperref[dp:pfour]{\S\ref*{dp:pfour}}\\
Every $j$&Bounds for the additional dimension&\hyperref[dp:all]{F}, \hyperref[dp:pall]{\S\ref*{dp:pall}}\\
$j=o(\sqrt n)$&Asymptotic dimension and the fourth-root correction&\hyperref[dp:small]{G}, \hyperref[dp:psmall]{\S\ref*{dp:psmall}}\\
Every $j$&Uniform transition for the fraction of the full space&\hyperref[dp:large]{H}, \hyperref[dp:plarge]{\S\ref*{dp:plarge}}\\
\bottomrule
\end{tabularx}
\end{center}

\section{The bases}
Give each power sum $p_i$ degree one and weight $i$. We work over $\Q$ in the ring $\Lambda$ of symmetric functions. Write $P_l$ for projection to degree $l$ and $\tau_l=\sum_{i\le l}P_i$. The rank $d=d(\lambda)$ of a partition $\lambda$ is its Durfee size. For $j\ge1$ put
\[
 \widehat s_\lambda^{\,j}=\tau_{d+j-1}s_\lambda,\qquad
 V^j_n=\Vect\{\widehat s_\lambda^{\,j}:\lambda\vdash n\},\qquad
 \cB^j_n=\{\widehat s_\lambda^{\,j}:\lambda\vdash n,\ \ell(\lambda)\le d(\lambda)+j-1\}.
\]
Clifford and Stanley \cite[Theorem 4.3]{CS} proved that $\cB^1_n$ is a basis of $V^1_n$. They conjectured the next assertion after checking dimensions through $n=14$.

\begin{maintheorem}[Clifford and Stanley, Conjecture 6.1]\label{two}
For every $n\ge1$, $\cB^2_n$ is a basis of $V^2_n$.
\end{maintheorem}

For three degrees the counts in \cite[\S6]{CS} first disagree at $n=4$. To specify the additional vectors, pad $\gamma$ by zeros to $d$ parts and put
\[
 \Lambda_d(\gamma)=(d+\gamma_1,\ldots,d+\gamma_d),\qquad
 D_d(\gamma)=P_d s_{\Lambda_d(\gamma)}.
\]
Write $p_{\le d}(t)$ for the number of partitions of $t$ with at most $d$ parts, taken as zero for $t<0$ and one for $t=0$.

\begin{maintheorem}\label{three}
A basis of $V^3_n$ consists of $\cB^3_n$ together with the following bottom Schur functions.
\[
      D_d(\gamma),\qquad d\ge2,\quad |\gamma|=n-d^2,\quad \ell(\gamma)\le d,\quad
          \gamma_i-\gamma_{i+1}<2\ \text{for some }i<d .
\]
In particular
\begin{equation}\label{dimension}
 \dim V^3_n=\#\cB^3_n+
     \sum_{d\ge2}\left(p_{\le d}(n-d^2)-p_{\le d}(n-2d^2+d)\right).
\end{equation}
\end{maintheorem}

At $n=4$ the additional vector is $P_2s_{22}=p_2^2/4-p_1p_3/3$. At $n=9$ there are two additional vectors, for $(d,\gamma)=(2,(3,2))$ and $(3,\varnothing)$. Formula~\eqref{dimension} gives $19$ in place of $17$.

\begin{maintheorem}\label{depth}
For all $n,j\ge1$, $\cB^j_n$ is linearly independent. For every $j\ge3$ its first failure to span is at $n=j+1$. There $V^j_n=\Lambda_n$ and the family has codimension one.
\end{maintheorem}

A repeated variable explains the correction in Theorem~\ref{three}. A polarized lowest term contains a squared Vandermonde. Coalescing two of its variables costs two extra degrees. At depth three this contribution first survives the truncation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[sea!10,rounded corners] (0,0) rectangle (6.8,2.95);
\fill[rust!9,rounded corners] (7,0) rectangle (13.8,2.95);
\foreach \x/\y/\name in {.85/1.61/1,2.82/1.61/2,4.79/1.61/3}{
 \draw[sea,line width=3.3pt,line cap=round] (\x,\y)--++(1.06,0);
 \draw[sea,thick] (\x,\y-.15)--++(0,.30) node[above] {$y_\name$};
 \draw[white,line width=.8pt,fill=sea] (\x+.47,\y) circle(.11);
}
\node[sea] at (3.4,2.56){Three separate intervals};
\node at (3.4,.91){$t_1t_2t_3\,\Delta_3(Y)^2 F(Y)$};
\node at (3.4,.35){degree $3$};
\draw[rust,line width=3.3pt,line cap=round] (7.95,1.61)--(10.25,1.61);
\draw[rust,line width=3.3pt,line cap=round] (11.45,1.61)--(12.75,1.61);
\foreach \x/\name in {7.95/1,11.45/2}{
 \draw[rust,thick] (\x,1.46)--++(0,.30) node[above] {$y_\name$};}
\foreach \x in {8.49,9.85,12.18}{\draw[white,line width=.8pt,fill=rust] (\x,1.61) circle(.11);}
\draw[<->,rust] (8.49,1.86)--node[above,font=\scriptsize]{$O(t_1)$}(9.85,1.86);
\node[rust] at (10.4,2.56){Two variables in the first interval};
\node at (10.4,.91){$\frac{t_1^4 t_2}{12}(y_1-y_2)^4 F(y_1,y_1,y_2)$};
\node at (10.4,.35){degree $5$};
\end{tikzpicture}
\caption{Integrating $\Delta_3^2 F$ on short intervals, as in \eqref{intervals}. The two points in one interval give two integration factors and a squared difference. The additional two degrees detect the restriction of $F$ to the diagonal.}\label{diagfig}
\end{figure}

\section{Expansion at two equal alphabets}\label{jet}
For a partition of rank $d$, let
\[
 \alpha_i=\lambda_i-d,\qquad \beta_i=\lambda'_i-d,\qquad
 A_i=\lambda_i-i,\qquad B_i=\lambda'_i-i\qquad(1\le i\le d).
\]
Let $R_d=\Q[x_1,\ldots,x_d]^{\mathfrak S_d}$, $\Delta_d(X)=\prod_{i<j}(x_i-x_j)$ and
\[
   \cR_d(s_\alpha\otimes s_\beta)=(-1)^{\sum_i B_i}s_\lambda.
\]
This defines a linear isomorphism from $R_d\otimes R_d$ to the rank-$d$ span, adding $d^2$ to the weight. In a pair of alphabets $X,Y$ of size $d$ put $p_m[X-Y]=p_m(X)-p_m(Y)$. The supersymmetric Schur factorization gives
\begin{equation}\label{factor}
             \cR_d(F)[X-Y]=(-1)^{\binom d2}
                       \prod_{i,j=1}^d(x_i-y_j)\,F(X,Y).
\end{equation}
All Schur functions of higher rank vanish here. For a direct verification use
$s_\lambda[X-Y]=\sum_{\mu\subseteq\lambda}(-1)^{|\lambda|-|\mu|}
s_\mu(X)s_{\lambda'/\mu'}(Y)$. Survival requires $\ell(\mu)\le d$ and $\lambda_i-\mu_i\le d$ for every $i$. This proves the vanishing. For rank $d$ cancellation of a common letter proves divisibility by every $x_i-y_j$. The top $X$-degree is attained only at $\mu=\Lambda_d(\alpha)$, and the top $Y$-degree only at $\mu=\alpha$. The first gives $(-1)^{|\beta|}(x_1\cdots x_d)^d s_\alpha(X)s_\beta(Y)$. After division, the bounds in the two degrees force bidegree $(|\alpha|,|\beta|)$, proving \eqref{factor}.

Write $I=(e_i(Y)-e_i(X):1\le i\le d)$ in $R_d\otimes R_d$. A polynomial belongs to $I^j$ precisely when it vanishes to order at least $j$ in $T$ after $X=Y+T$, meaning $x_i=y_i+t_i$. Indeed the Jacobian of the elementary functions is invertible over $\Q(Y)$, and the differences are independent polynomial coordinates over $R_d(X)$. Every power sum $p_m[X-Y]$ vanishes to first order or higher. The prefactor in \eqref{factor} has order exactly $d$.

\begin{lemma}\label{jets}
The classes of $s_\alpha(X)s_\beta(Y)$ for $\beta_1<j$ form a basis modulo $I^j$. Each $\cR_d(F)$ with $F\in I^j$ agrees through degree $d+j-1$ with a linear combination of Schur functions of strictly higher rank.
\end{lemma}
\begin{proof}
The products of fewer than $j$ elementary functions of $Y$ form a basis over $R_d(X)$ in the quotient, by translation of the generators. They span the same space as the $s_\beta(Y)$ with $\beta_1<j$, by the dual Jacobi--Trudi determinant and the triangular transition matrix, or by Pieri.

For the second assertion expand in the elementary differences. Each difference belongs to the ideal generated by $p_m(X)-p_m(Y)$ by Newton's identities. Thus $F$ is a sum of terms $G(X,Y)$ times $j$ such power-sum differences. In $\Lambda$ multiply $\cR_d(G)$ by the corresponding $j$ power sums. This has degree at least $d+j$, since Giambelli expresses a rank-$d$ Schur function as a determinant of $d$ hooks. The product has rank at least $d$ in every Schur term by the Littlewood--Richardson rule. The sum of these lifts agrees with $\cR_d(F)$ after evaluation on $X-Y$. By \eqref{factor} their difference has only ranks greater than $d$. One can work throughout in the given weight.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{depth}]
In a relation take the smallest rank $d$ present. Substitute $X-Y$ on $d$ pairs. Through order $d+j-1$ in $T$ the higher ranks contribute zero, since their full functions vanish and the omitted terms have higher order. Thus the rank-$d$ polynomial belongs to $I^j$ by \eqref{factor}. But $\ell(\lambda)=d+\beta_1$, so Lemma~\ref{jets} forces all its coefficients to vanish.

For $n\le j$ the entire Schur basis occurs. At $n=j+1\ge4$ every nonhook is retained in full. From every hook only the $p_1^n$ term is removed. If a linear combination of these truncated hooks lies in the nonhook span, the hook coefficients of the original combination must be proportional to those of $p_1^n$. Under the Hall product the squared norm of the hook projection of $p_1^n$ is strictly smaller than $n!$, since a nonhook exists and its degree as a character is positive. Hence projecting away $p_1^n$ and then back to the hook span is invertible on that span. This proves the assertion as only $(1^n)$ is missing from the proposed index set.
\end{proof}

\section{The lowest degree and the two-degree basis}\label{proof2}
Put $q_m=p_m/m$. For $P$ homogeneous of degree $l$ define its polarization by
\[
   \mathscr P_l(P)=[t_1\cdots t_l]\,
       P\big|_{q_m=\sum_i t_i x_i^{m-1}}.
\]
This is an isomorphism in weight $n$ onto the symmetric polynomials in $l$ letters homogeneous of ordinary degree $n-l$, as one sees on monomials. Applying it to $P_d\cR_d(F)$ amounts to taking the squarefree coefficient of order $d$ in \eqref{factor} at $X=Y+T$, since $q_m[X-Y]=\sum_i t_i y_i^{m-1}+O(T^2)$. Thus
\begin{equation}\label{leading}
 \mathscr P_d(P_d\cR_d(F))=\Delta_d^2 F(X,X).
\end{equation}
Write $\cD_d(f)=\mathscr P_d^{-1}(\Delta_d^2f)$ for $f\in R_d$. In particular $\cD_d(s_\gamma)=(-1)^{\binom d2}D_d(\gamma)$.

\begin{proof}[Proof of Theorem~\ref{two}]
Independence is Theorem~\ref{depth}. Take a linear combination at rank $d$. Reduce its polynomial $F$ modulo $I^2$ by Lemma~\ref{jets}. The chosen representatives give precisely the permitted rows. What remains through degree $d+1$ is the degree-$d+1$ part of a combination of rank $d+1$, hence a linear combination of $\cD_{d+1}(f)$. Each pure lowest term at rank $d+1$ is a combination of two-degree truncations at that rank. Indeed conjugating a Schur function multiplies its degree-$l$ part by $(-1)^{n-l}$, so an average with the signed transpose cancels the second degree. Apply the reduction again at rank $d+1$. Each step raises the rank. Since the rank cannot exceed $\sqrt n$, the process terminates.
\end{proof}

\section{The additional vectors at depth three}\label{proof3}
We first produce a lowest term at rank $r$ using the middle degree at rank $r-1$. We then determine when the lowest term is detected on $r-1$ pairs of variables.

\subsection{A change of rank}
\begin{lemma}\label{middle}
For every $r\ge2$ and every homogeneous $f\in R_r$, $\cD_r(f)$ lies in the span of the middle terms $P_r s_\lambda$ with $d(\lambda)=r-1$. Consequently $\cD_r(f)$ belongs to $V^3_n$ at the corresponding weight.
\end{lemma}
\begin{proof}
We give the polarization explicitly. For $X=(x_1,\ldots,x_r)$ write $X_i$ for $X$ with $x_i$ omitted and $L_i=\prod_{a\ne i}(x_i-x_a)$. Then
\begin{equation}\label{off}
 \mathscr P_r\big(P_r\cR_{r-1}(F)\big)
       =\Delta_r^2 \sum_{i\ne j}\frac{F(X_j,X_i)}{(x_j-x_i)L_i L_j}.
\end{equation}
Indeed the signed hooks $H_{ab}=(-1)^b s_{(a+1,1^b)}$ satisfy
\[
   \sum_{a,b\ge0} H_{ab} u^a v^b
        =\frac{\exp(\sum_{m\ge1}q_m(u^m-v^m))-1}{u-v}
\]
by the hook expansion in elementary and complete functions. The linear term polarizes to $x^{a+b}$. The quadratic term polarizes to
\[
           \frac{x^a y^b-y^a x^b}{x-y},
\]
by extracting $u^av^b$ from $(u-v)/((1-ux)(1-uy)(1-vx)(1-vy))$. Giambelli uses $r-1$ hooks, so exactly one entry supplies the quadratic term. For $F=s_\alpha\otimes s_\beta$, give that entry the ordered pair $(x_i,x_j)$, with $x_i$ in the arm and $x_j$ in the leg. The other entries use the $r-2$ remaining variables in all orders. The two alternants have variable lists $(x_i,X\setminus\{x_i,x_j\})$ and $(x_j,X\setminus\{x_i,x_j\})$ in that order. Moving both first variables into position gives sign $(-1)^{i+j-3}$. Since $\Delta_{r-1}(X_i)=(-1)^{i-1}\Delta_r(X)/L_i$, this gives \eqref{off}. The reverse ordered pair accounts for the second numerator term.

Take
\[
         F(U,V)=(p_1(V)-p_1(U))a(U)(b(V)-b(U)).
\]
The first factor cancels the difference in \eqref{off}. The second difference permits inclusion of the diagonal terms. Since $\sum_i1/L_i=0$, the result is
\[
     \Delta_r^2\,L(a)L(b),\qquad L(a)=\sum_i a(X_i)/L_i .
\]
Expanding an alternant along its row of ones gives
$L(s_{\mu+(1^{r-1})})=(-1)^{r-1}s_\mu(X)$ for every $\ell(\mu)\le r-1$. Products of two such Schur functions span $R_r$. In fact expand a Jacobi--Trudi determinant of size $r$ along one row. The minors are sums of products of at most $r-1$ complete functions and hence expand in Schur functions of length at most $r-1$ by Pieri. This proves the first assertion. The middle degree of a three-degree truncation is isolated by taking the appropriate sum or difference with its transpose, since conjugation of Schur functions multiplies degree $l$ at weight $n$ by $(-1)^{n-l}$.
\end{proof}

\subsection{One repeated variable}
Let $X=Y+T$ with $Y$ now of size $s$. From $q_m[X-Y]=\sum_i\int_{y_i}^{y_i+t_i} z^{m-1}\,dz$ we obtain
\begin{equation}\label{intervals}
 \cD_r(f)[X-Y]=\frac1{r!}\sum_{\phi:[r]\to[s]}
       \int_{\prod_{i=1}^r[y_{\phi(i)},y_{\phi(i)}+t_{\phi(i)}]}
                    \Delta_r(z)^2 f(z)\,dz.
\end{equation}
It suffices to apply polarization to monomials in the $q_m$. The integrals are polynomial antiderivatives. A fibre of $\phi$ of size $a$ contributes at least $a^2$ to the order, from $a$ integrals and $\binom a2$ squared differences. At $s=r-1$ the minimum is $r+2$. Its coefficient at $t_i^4\prod_{j\ne i}t_j$ is
\begin{equation}\label{collision}
    \frac1{12}\Delta_{r-1}(Y)^2\prod_{j\ne i}(y_i-y_j)^2 f(Y,y_i).
\end{equation}
Indeed there are $r!/2$ assignments and the integral of $(u-v)^2$ over the unit square is $1/6$. This is the calculation in Figure~\ref{diagfig}. The coefficient vanishes for every $i$ exactly when $f$ is divisible by $\Delta_r^2$, since a symmetric polynomial vanishing on a diagonal is divisible by the square of its defining difference.

\begin{lemma}\label{lift}
If $r\ge2$ and $\Delta_r^2$ divides $f$, then $\cD_r(f)$ agrees through degree $r+2$ with a combination of Schur functions of ranks at least $r$.
\end{lemma}
\begin{proof}
Choose a combination $A$ at rank $r$ with $P_r A=\cD_r(f)$ by \eqref{leading}. Average with the signed transpose to kill degree $r+1$. On $r-1$ pairs the full function $A$ vanishes. Since \eqref{collision} is zero, the order-$r+2$ term of $P_{r+2}A$ there is zero. Equivalently its polarization vanishes on lists with at most $r-1$ distinct values. Indeed the coefficient for each list of repetition numbers in the linear substitution $q_m\mapsto\sum t_i y_i^{m-1}$ is the polarized value divided by the product of the factorials of those numbers.

By the radicality theorem for Vandermonde minors \cite{WY}, the ideal of these lists is generated by $\Delta_r$ on all $r$-subsets. Symmetrizing such a representation first on each subset and its complement, the multiplier of each Vandermonde becomes alternating on that subset and hence contributes a second Vandermonde. Thus the polarized polynomial is a sum of symmetrizations of
\[
             \Delta_r(z)^2 a(z)\,b(z_{r+1},z_{r+2}),
               \qquad z=(z_1,\ldots,z_r),
\]
where both $a,b$ are symmetric in their own variables. By polarization of a product, this is the degree-$r+2$ term of a combination of products of rank-$r$ Schur functions with two power sums, up to nonzero scalar factors. These products start in degree $r+2$ and have only ranks at least $r$ by Littlewood--Richardson. Subtract the combination from $A$.
\end{proof}

\subsection{Proof of Theorem~\ref{three}}
The Schur functions $s_\gamma$ with at least one adjacent gap less than two, including padding, represent a basis of $R_d/(\Delta_d^2)$ for $d\ge2$. In lexicographic order the leading monomials of $\Delta_d^2s_\xi$ have exponents $\xi+2(d-1,d-2,\ldots,0)$. These are exactly the strictly separated lists with all gaps at least two. The leading monomials of $s_\gamma$ have exponents $\gamma$, so triangular elimination gives the basis and the count in \eqref{dimension}.

To prove independence, take the smallest rank $d$ in a relation, counting $\cD_d$ at rank $d$. If $d\ge2$ evaluate on $d-1$ pairs through order $d+2$. All truncated Schur terms vanish to this order, as their full versions vanish and the discarded terms have degree at least $d+3$. Pure terms $\cD_r$ with $r>d$ also vanish to this order by \eqref{intervals}, since every assignment has cost at least $r+2(r-d+1)$. Equation~\eqref{collision} and the quotient basis force all extra coefficients at rank $d$ to vanish. Now evaluate on $d$ pairs to the same order. The pure terms of higher rank cost at least $d+3$. Lemma~\ref{jets} forces the remaining rank-$d$ coefficients to vanish. For $d=1$ only the latter step is needed.

For spanning work downwards in rank, proving for each $d$ that the proposed basis spans the three-degree truncations of rank $d$ and, for $d\ge2$, all pure terms $\cD_d(f)$. Assume both statements at higher ranks. For a pure term reduce $f$ modulo $\Delta_d^2$. The chosen representatives occur by Lemma~\ref{middle}, and the remainder is $\tau_{d+2}A$ for ranks at least $d$ by Lemma~\ref{lift}. Thus in both cases it suffices to treat $\tau_{d+2}A$.

At rank $d$ apply Lemma~\ref{jets} with $j=3$. This leaves the prescribed family and a truncation through $d+2$ of ranks at least $d+1$. Rank $d+2$ gives only pure terms. Rank $d+1$ gives a pure term and a middle term, the latter isolated by transpose from three-degree truncations of that rank. These are covered by the induction hypothesis. This proves spanning.\hfill$\square$

\section{Recovering a partition}\label{recover}
Write $H=(h_1,\ldots,h_d)$, where $h_i=A_i+B_i+1$ are the principal hook lengths, and let $H(i,u)$ replace $h_i$ by $u,h_i-u$ for $0<u<h_i$. A cycle list includes its fixed points. Use $\chi^\lambda$ for the irreducible character. The bottom term with positive leading sign is $(-1)^{\sum B_i}P_ds_\lambda$.

\begin{maintheorem}\label{recovery}
For fixed $n,d$, two partitions give the same bottom term with positive leading sign exactly when one pair $(\alpha,\beta)$ is obtained from the other by interchanging the two diagrams and transferring full columns of height $d$ between them, with either operation optional. The two lowest terms together determine the partition even up to a common nonzero scalar. Explicitly
\begin{equation}\label{hookread}
          A_i-B_i=\sum_{u=1}^{h_i-1}
                 \frac{\chi^\lambda(H(i,u))}{\chi^\lambda(H)}
                   \qquad(1\le i\le d).
\end{equation}
Thus the lexicographically greatest cycle list of minimum length with nonzero character, together with its single splits and the corresponding values, suffices.
\end{maintheorem}

\begin{proof}
By \eqref{leading} the first equality is equivalent to equality of $s_\alpha s_\beta$ in $d$ variables. For $d\ge2$ restrict to $\mathrm{SL}_d$. Rajan's unique decomposition theorem \cite{R} recovers the unordered pair of simple factors up to determinant, omitting trivial factors and then padding the list to size two. The total degree fixes the sum of the removed column counts. The converse follows by multiplication by determinants, and $d=1$ is immediate.

One can recover the ordered pair from two degrees directly. Substitute $X-Y$ as in \eqref{factor} and divide the first two orders by the known prefactor, retaining the value and first derivatives of $F=s_\alpha(X)s_\beta(Y)$ at $X=Y$, up to scale. Dividing the derivatives in $X$ by the value gives the logarithmic derivatives of $s_\alpha$, which determine it up to scale in characteristic zero. The same holds for the other factor. Schur functions for different partitions of length at most $d$ are linearly independent.

For the explicit formula the minimum length is $d$ by \eqref{leading}. The Murnaghan--Nakayama rule gives $\chi^\lambda(H)=(-1)^{\sum B_i}$. Indeed the longest removable rim hook is unique, of length $h_1$ and height $B_1$ in the sign convention. Its removal leaves the diagram with the first row and column deleted. This follows also in the bead description by moving the largest bead into the smallest hole. Iterating proves lexicographic maximality and gives the same reduction for any initial segment of $H$.

Let $\lambda^{[i]}$ be the partition remaining after $i-1$ such steps. The sum of transpositions acts on its representation by the sum of its contents, namely $\frac12\sum_{j\ge i} h_j(A_j-B_j)$, as in the content calculation of Miller \cite[\S3]{M}. Take the trace after multiplying by a permutation with cycle lengths $h_i,\ldots,h_d$. Joining two cycles gives a list shorter than the minimum, hence zero. Splitting a cycle of size $h_j$ gives $h_j$ choices at each directed distance $u$, counting each transposition twice overall. Dividing by the character on the original list and restoring the initial hooks cancels their common sign. Thus
\[
   \sum_{j\ge i} h_j(A_j-B_j)=
     \sum_{j\ge i} h_j \sum_{u=1}^{h_j-1}
               \frac{\chi^\lambda(H(j,u))}{\chi^\lambda(H)} .
\]
Subtract the identity at $i+1$ to obtain \eqref{hookread}. Together with $A_i+B_i=h_i-1$ this recovers all coordinates.
\end{proof}

Chow and Paulhus \cite{CP} and Miller \cite{M} recover characters by querying table entries. We record the query count when the normalized lowest term has already been given. The restriction to the next degree matters.
\begin{corollary}\label{query}
Given the bottom term with positive leading sign, at most
\[
        1+\left\lceil\log_2\big(1+\lfloor h_d/2\rfloor\big)\right\rceil
\]
adaptive queries for normalized characters $\chi^\lambda(\mu)/\chi^\lambda(H)$ on lists of length $d+1$ suffice. For hooks the optimum worst-case count is $\lceil\log_2(1+\lfloor n/2\rfloor)\rceil$.
\end{corollary}
\begin{proof}
Splitting $h_d$ and removing the initial hooks reduces to a hook of size $h_d$. The quadratic hook formula above, or the hook character generating function, gives
\[
 \chi^\lambda(H(d,u))/\chi^\lambda(H)
             =\one_{u\le A_d}-\one_{u\le B_d}.
\]
For $1\le u\le\lfloor h_d/2\rfloor$ this tests whether $u>\min(A_d,B_d)$ and, if so, gives the sign of $A_d-B_d$. Put $m=\lfloor h_d/2\rfloor$. There are $m$ possible unequal pairs up to order, plus the equal pair when $h_d$ is odd. With $t$ queries one can handle $2^t-1$ possible unequal pairs up to order and the possible tie. Test the first $\min(m,2^{t-1})$ possibilities together. A nonzero answer supplies the sign and permits binary search within the tested block. A zero answer leaves at most $2^{t-1}-1$ unequal possibilities and any tie. For hooks the bound is necessary by the same recurrence, since on the nonzero branch with fixed sign each further answer is binary and at depth zero no unsigned unequal pair can be resolved.

Once $A_d,B_d$ are known the first assertion of Theorem~\ref{recovery} leaves at most two candidates. If distinct they are separated by at least one of the splits in \eqref{hookread}. The count concerns queries only. It allows computing the candidate values beforehand.
\end{proof}

\section{How many terms are missing?}
For $\lambda\vdash n$, let $d=d(\lambda)$ be the side of its Durfee square and $\ell(\lambda)$ its number of parts. Work over $\Q$ and give $p_i$ weight $i$ and degree one. Write $P_l$ for projection onto degree $l$ and $\tau_l=\sum_{k\le l}P_k$. The least degree in $s_\lambda$ is $d$. Clifford and Stanley \cite[\S6]{CS} define the $j$-bottom Schur function by
\[
          \widehat s_\lambda^{\,j}=\tau_{d+j-1}s_\lambda.
\]
In the character table this keeps the entries on permutations with at most $d+j-1$ cycles, counting fixed points, and sets the rest to zero. The rank of that matrix is the dimension of
\[
   V_n^j=\Vect\{\widehat s_\lambda^{\,j}:\lambda\vdash n\}.
\]
Let $\vt=\dim V_n^j$. Let $\cB_n^j$ be the subfamily indexed by $\ell(\lambda)\le d(\lambda)+j-1$, and write $\bt$ for the number of these indices. Work with $n,j\ge1$.

Clifford and Stanley proved that $\cB_n^1$ is a basis and conjectured the same for $\cB_n^2$. Their computations showed a discrepancy at depth three. Theorems~\ref{two} and \ref{three} settle these first cases. To pass to depth four we keep track of both the starting degree and the truncation degree.

Put $(q)_a=\prod_{i=1}^a(1-q^i)$ and $\gb ab=(q)_a/((q)_b(q)_{a-b})$. Cutting at the square gives
\begin{equation}\label{dp:basecount}
 b_j(n)=[q^n]\sum_{d\ge1}\frac{q^{d^2}}{(q)_d}\gb{d+j-1}{j-1}.
\end{equation}

\begin{maintheorem}\label{dp:four}
The four-degree space is the direct sum of its separate power-sum degrees. A basis consists of $\cB_n^4$ and the polynomials specified in \S\ref{dp:fourbasis}. Its dimension is
\begin{equation}\label{dp:fourformula}
 v_4(n)=b_4(n)+[q^n]\sum_{d\ge2}
        \frac{q^{d^2+1}(1-q^{(d-1)^2})}{(1-q)(q)_{d-1}}.
\end{equation}
\end{maintheorem}
For example $v_4(22)=365+41=406$. For three degrees the corresponding summand is $q^{d^2}(1-q^{d(d-1)})/(q)_d$. The change in denominator comes from distinguishing one of the variables at depth four.

\begin{maintheorem}\label{dp:all}
For $j\ge3$ put $t=j-3$. Then
\begin{equation}\label{dp:bounds}
 [q^n]\sum_{d\ge t+4}
 \frac{q^{d^2+t^2}(1-q^{(d-t)(d-t-1)})}{(q)_t(q)_{d-t}}
 \ \le\ v_j(n)-b_j(n)\ \le\
       \sum_{h=1}^{\lfloor(j-1)/2\rfloor}b_{j-2h}(n).
\end{equation}
\end{maintheorem}

\begin{maintheorem}\label{dp:small}
Let $G(n)$ count partitions of $n$ with adjacent gaps at least two. Put
\[
 \kappa=\frac{\pi}{\sqrt{15}},\quad \varphi=\frac{1+\sqrt5}{2},\quad
 c=\frac{1-\varphi^{-1}}{\kappa}.
\]
For $1\le j=o(\sqrt n)$ one has $v_j(n)\sim b_j(n)$. For $1\le j=o(n^{1/4})$,
\[
 v_j(n)\sim b_j(n)\sim G(n)\frac{(c\sqrt n)^{j-1}}{(j-1)!}.
\]
Proposition~\ref{dp:critical} gives the correction factor for $j=O(n^{1/4})$. For $j=o(n^{1/4})$ with $j\ge3$,
\begin{equation}\label{dp:error}
 v_j(n)-b_j(n)\sim b_{j-2}(n),\qquad
 \frac{v_j(n)-b_j(n)}{b_j(n)}
          \sim\frac{(j-1)(j-2)}{c^2 n}.
\end{equation}
\end{maintheorem}

Let $p(n)$ denote the number of unrestricted partitions and $a_n=\sqrt{6n}/\pi$.
\begin{maintheorem}\label{dp:large}
Uniformly for all positive integers $j$,
\[
 \frac{v_j(n)}{p(n)}=\exp\!\left(-\frac{a_n}{2}e^{-j/a_n}\right)+o(1).
\]
For each $0<\theta<1$ the first depth at which the dimension is at least $\theta p(n)$ is
\[
        a_n\big(\log(a_n/2)-\log(-\log\theta)\big)+o(\sqrt n).
\]
\end{maintheorem}

Two mechanisms enter the proof. On a list of $l$ variables, the lowest terms of rank at least $r$ vanish whenever fewer than $r$ different values occur. To separate a single degree in a truncation we use two determinants, each on $r$ variables. We arrange for every variable to occur in at least one of the two determinants.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.97cm,y=.88cm,>=Stealth,font=\small]
\fill[sea!9,rounded corners] (0,0) rectangle (6.9,3.52);
\fill[rust!8,rounded corners] (7.15,0) rectangle (14.05,3.52);
\node[sea] at (3.45,3.08){A surviving term};
\node[rust] at (10.60,3.08){A term killed by the square};
\foreach \x/\u/\v in {0/1/1,1/2/2,2/3/5,3/4/6}{
 \draw[sea,fill=white] (1.6+1.23*\x,2.33) circle(.25);
 \draw[sea,fill=white] (1.6+1.23*\x,1.32) circle(.25);
 \node at (1.6+1.23*\x,2.33){$\u$};
 \node at (1.6+1.23*\x,1.32){$\v$};
}
\foreach \x/\u/\v in {0/1/1,1/2/2,2/3/3,3/4/5}{
 \draw[rust,fill=white] (8.75+1.23*\x,2.33) circle(.25);
 \draw[rust,fill=white] (8.75+1.23*\x,1.32) circle(.25);
 \node at (8.75+1.23*\x,2.33){$\u$};
 \node at (8.75+1.23*\x,1.32){$\v$};
}
\foreach \x in {1.6,2.83,8.75,9.98,11.21}{\draw[gray,densely dotted,thick] (\x,2.07)--(\x,1.58);}
\foreach \x in {4.06,5.29}{\draw[sea,thick] (\x,2.07)--(\x,1.58);}
\draw[rust,thick] (12.44,2.07)--(12.44,1.58);
\foreach \x in {0,7.15}{\node at (\x+.63,2.33){$U$};\node at (\x+.63,1.32){$V$};}
\node at (3.45,.47){$s_{22}[U-V]=\prod_{i=3,4}\prod_{j=5,6}(x_i-x_j)$};
\node at (10.60,.47){$s_{22}[U-V]=s_{22}[x_4-x_5]=0$};
\end{tikzpicture}
\caption{Two four-element lists in a polarization on six letters. Equal entries cancel in $U-V$. A square of side two forces both lists to retain two letters. Thus the only surviving contributions use two pairs and two singletons. The sixth letter on the right belongs to a block of size three and appears in neither list.}\label{dp:diagram}
\end{figure}

\section{Two filtrations}\label{dp:jet}
Let $\cF_r$ be the span of Schur functions of rank at least $r$, and $E_l$ the space of degree $l$ in the power sums. We suppress weight $n$ on subspaces. The rank of a diagram is its Durfee size. We have $\cF_1=\Lambda_n$ and $P_l\cF_r=0$ for $l<r$ by the Giambelli determinant of hooks. Here and below $\cF_r$ for $r<1$ means $\cF_1$ at positive weight. In the graded ring, rank at least $r$ defines an ideal by the Littlewood--Richardson rule.

\subsection{The common cutoff}
For a partition of rank $r$ use $\alpha_i=\lambda_i-r$, $\beta_i=\lambda'_i-r$ for $1\le i\le r$. Write $R_r$ for symmetric polynomials in $r$ letters and $\Delta_r(X)=\prod_{i<j}(x_i-x_j)$. Define
\[
 \cR_r(s_\alpha\otimes s_\beta)=(-1)^{|\beta|+\binom r2}s_\lambda .
\]
This identifies $R_r\otimes R_r$ with the rank-$r$ span, adding $r^2$ to the weight. For two alphabets $X,Y$ of size $r$ put $p_m[X-Y]=p_m(X)-p_m(Y)$. Then
\begin{equation}\label{dp:factor}
    \cR_r(F)[X-Y]=(-1)^{\binom r2}\prod_{i,j=1}^r(x_i-y_j)\,F(X,Y),
                 \qquad\cF_{r+1}[X-Y]=0.
\end{equation}
Indeed in the expansion of $s_\lambda[X-Y]$ into
$(-1)^{|\lambda|-|\mu|}s_\mu(X)s_{\lambda'/\mu'}(Y)$ one needs $\ell(\mu)\le r$ and $\lambda_i-\mu_i\le r$ for every $i$. This proves the vanishing. At rank $r$, cancelling any common letter gives divisibility by $x_i-y_j$. The greatest $X$- and $Y$-degrees occur at $\mu=(r+\alpha_i)_{i=1}^r$ and at $\mu=\alpha$ respectively. The resulting bounds force the quotient to have bidegree $(|\alpha|,|\beta|)$, and the top $X$-degree gives the stated product. In particular the kernel in the full ring is $\cF_{r+1}$, by testing successively on smaller alphabets.

Recall the common cutoff in \S\ref{jet}. At $x_i=y_i+t_i$ the product in \eqref{dp:factor} has order $r$ in $T=(t_i)$. In $R_r\otimes R_r$, order at least $a$ is equivalent to membership in
$I^a$ with $I=(e_i(X)-e_i(Y):1\le i\le r)$. Indeed the differences are polynomial coordinates over $R_r(Y)$ and their linear parts have invertible matrix over $\Q(Y)$. Modulo $I^a$, the products $s_\alpha(X)s_\beta(Y)$ with $\beta_1<a$ are a basis. Translate the elementary generators over $R_r(X)$ and use dual Jacobi--Trudi and Pieri to replace products of fewer than $a$ elementary functions by these Schur functions.

If $F\in I^a$, write $F$ as a sum of $G$ times $a$ differences of power sums, using Newton's identities. Replacing $G$ by $\cR_r(G)$ and each difference by the corresponding power sum gives a lift in $\cF_r$ starting in degree at least $r+a$. By \eqref{dp:factor} it differs from $\cR_r(F)$ by an element of $\cF_{r+1}$.

\begin{lemma}\label{dp:rect}
The images $\tau_l s_\lambda$ for $d(\lambda)\ge r$ and $\ell(\lambda)\le l$ form a basis of $\tau_l\cF_r$. The family $\cB_n^j$ is independent for every $j$.
\end{lemma}
\begin{proof}
At rank $u\ge r$ apply the preceding reduction with $a=l-u+1$ and pass the remainder to rank $u+1$. Since $\ell(\lambda)=u+\beta_1$, this gives the spanning assertion. For either independence assertion take the least rank $u$ in a relation and evaluate on $u$ pairs. Through the cutoff for this rank the higher ranks give zero, since their full versions vanish and their discarded terms have strictly higher order. The basis modulo $I^a$ forces the coefficients at $u$ to vanish.
\end{proof}

\subsection{Polarization}
For $P\in E_l$ write
\[
 \PP_l P=[t_1\cdots t_l]\,
       P\big|_{p_m/m=\sum_i t_i z_i^{m-1}}.
\]
This identifies weight $n$ with $R_l$ in ordinary degree $n-l$, by inspection of monomials. From \eqref{dp:factor},
\begin{equation}\label{dp:bottom}
               \PP_r P_r\cR_r(F)=\Delta_r^2 F(X,X).
\end{equation}
Here one takes the squarefree coefficient of order $r$ in $T$. Let $\cI_{r,l}\subset E_l$ consist of terms whose polarizations vanish on lists with fewer than $r$ distinct values. Use $1\le r\le l$.
\begin{proposition}\label{dp:lowest}
One has
\[
 \cI_{r,l}=P_l\!\left(\cF_r\cap\ker\tau_{l-1}\right),
 \qquad
 \dim\cI_{r,l}=\#\{\lambda\vdash n:d(\lambda)\ge r,\ \ell(\lambda)=l\}.
\]
\end{proposition}
\begin{proof}
For the inclusion from right to left evaluate on $r-1$ pairs and take order $l$. The coefficient at each exponent list equals the polarization on the corresponding repeated letters divided by the product of the multiplicity factorials. Conversely, by Watanabe and Yanagawa \cite[Theorem 1.1]{WY}, the ideal of such lists is generated by Vandermonde determinants on $r$-subsets. Symmetrize first on a subset and its complement. Its alternating multiplier contributes another Vandermonde. Thus every invariant in the ideal is a sum of averages of
\[
                 \Delta_r(z_1,\ldots,z_r)^2\,f(z_1,\ldots,z_r)
                                   g(z_{r+1},\ldots,z_l)
\]
with both factors symmetric on their respective lists. By \eqref{dp:bottom} and polarization of a product these arise from rank-$r$ Schur functions multiplied by $l-r$ power sums, starting in degree $l$. For $r=1$ this is immediate. Subtract the two consecutive dimensions in Lemma~\ref{dp:rect}.
\end{proof}

For an arbitrary truncation the image can exceed $\cI_{r,l}$. A useful sharp threshold is
\begin{proposition}\label{dp:square}
For $n\ge l\ge r^2$, $P_l\cF_r=E_l$. In fact projection onto all degrees at least $r^2$ together is onto. For $r>1$ the threshold cannot be decreased uniformly in $n$.
\end{proposition}
\begin{proof}
At weight $r^2$ the square Schur function has a nonzero $p_1^{r^2}$ coefficient. Multiply by $p_1^{l-r^2}$. The operators
\[
         D_a=\sum_{m\ge1}m p_{m+a}\frac{\partial}{\partial p_m}
                         \qquad (a\ge1)
\]
preserve degree and $\cF_r$. On the difference of $r-1$ pairs they are simultaneous vector fields $\sum_z z^{a+1}\partial_z$ in the two alphabets, so they preserve the kernel. Starting from $p_1^l$ they span all degree-$l$ monomials. Each application can create a new part greater than one, and all other terms have fewer such parts. Induct on that number. This constructs any prescribed degree-$l$ term with no terms above $l$. Descend in $l$ for simultaneous surjectivity. At $n=r^2-1$ the domain vanishes.
\end{proof}

\section{Isolating one degree}\label{dp:cover}
The next argument produces elements supported in just one degree of $V_n^j$. This is the step that permits a lower bound for the error, since a projection of a truncated polynomial need not itself be one of the truncations.

\begin{lemma}\label{dp:coverlemma}
Let $a=j-1$, $r\ge a$, $r\ge1$ and $k=r+a$. Suppose two $r$-subsets $U,V$ cover $[k]$. Every symmetric polynomial in the ideal generated by the products $\Delta(U)\Delta(V)$ over all such pairs belongs, in ordinary degree $n-k$, to
$\PP_k(V_n^j\cap E_k)$. Here $\Delta(U)$ is the Vandermonde on the indicated variables.
\end{lemma}
\begin{proof}
The case $a=0$ is \eqref{dp:bottom}. We may take all letters distinct. The signed hook $H_{bc}=(-1)^c s_{(b+1,1^c)}$ has generating function
\[
  \sum_{b,c\ge0}H_{bc} u^b v^c=
       \frac{\exp(\sum_{m\ge1}(p_m/m)(u^m-v^m))-1}{u-v}.
\]
Under polarization on a nonempty block $B$ the right hand side becomes
\begin{equation}\label{dp:hook}
             \frac{(u-v)^{|B|-1}}{\prod_{i\in B}(1-uz_i)(1-vz_i)}.
\end{equation}
By partial fractions its coefficients are linear combinations of $z_i^b z_h^c$, $i,h\in B$, with multipliers independent of $b,c$. On a singleton the two indices agree. On a larger block the diagonal coefficient is zero by evaluating the numerator at $u=v=1/z_i$. On a pair $\{i,h\}$ the coefficient is
$(z_i^b z_h^c-z_h^b z_i^c)/(z_i-z_h)$.

In the signed Giambelli determinant for $\cR_r(F)$ the $r$ hooks receive disjoint nonempty blocks. After summing over the determinant permutations and assignments of blocks to rows, each term uses two lists $U,V$ of size $r$, with one index of each list in each block. Its dependence on $F$ is
\begin{equation}\label{dp:factorUV}
                   \Delta(U)\Delta(V)F(U,V).
\end{equation}
Indeed for $F=s_\alpha\otimes s_\beta$ the two determinants have exponents $\alpha_i+r-i$ and $\beta_i+r-i$ respectively. The determinant permutation assigns the leg exponents and the ordering of the blocks assigns the arm exponents. This gives the two alternants, with the same block order in both. Linearity gives the assertion.

Use $F$ with a factor $s_{(a^a)}[U-V]$. If fewer than $a$ blocks have size at least two, cancellation of the common letters gives zero by \eqref{dp:factor}. Consequently all degrees below $k$ vanish and in degree $k$ there are exactly $a$ pairs and $r-a$ singletons. See Figure~\ref{dp:diagram}. Write $U=Z\cup A$, $V=Z\cup B$ with $Z=U\cap V$. List the singletons first on both sides. Summing over bijections between $A$ and $B$ gives, apart from a fixed sign from ordering,
\[
                    \det\left[\frac1{z_i-z_h}\right]_{i\in A,h\in B}.
\]
The sign of each bijection comes from permuting the second alternant. The Cauchy determinant formula and $s_{(a^a)}[A-B]=\prod_{i\in A,h\in B}(z_i-z_h)$ leave precisely $\pm\Delta(A)\Delta(B)$.

More generally replace the square by any Schur function of rank $a$ evaluated on $U-V$. Formula~\eqref{dp:factor} allows an arbitrary symmetric multiplier on each of $A,B$. One can also multiply by symmetric polynomials on $U$ and use $p_m(Z)=p_m(U)-p_m(A)$ to obtain arbitrary symmetric factors on $Z$. Thus we obtain the averages of
\begin{equation}\label{dp:fourvand}
          \Delta(U)\Delta(V)\Delta(A)\Delta(B)\,g(Z,A,B)
\end{equation}
over all labelled decompositions, for $g$ separately symmetric in the three groups. All constants removed are nonzero and independent of the decomposition. Conversely, in symmetrizing a multiple of $\Delta(U)\Delta(V)$ the multiplier must alternate in $A$ and in $B$ and be symmetric in $Z$. This gives exactly \eqref{dp:fourvand}, proving the lemma.
\end{proof}

\begin{corollary}\label{dp:laplace}
If $k=d+t=r+a$, $d\ge r\ge a$ and $0\le t\le d$, every average of
\[
                  \Delta_d(X)^2\Delta_t(Y)^2\,g(X,Y)
\]
over decompositions into groups of sizes $d,t$ gives a pure element of $V_n^{a+1}$ under inverse polarization. In particular $\cI_{k-1,k}\subseteq V_n^4$ for every $k\ge4$.
\end{corollary}
\begin{proof}
Apply the alternating multilinear identity
\[
 \Delta_d(X)\Delta_t(Y)=
       \sum_{\substack{J\subset X\\ |J|=t}}\pm
         \Delta_d((X\setminus J)\cup Y)\Delta_t(J).
\]
To see it, expand the $t$ Vandermonde columns of $Y$ of height $d$ in the basis of columns of $X$ and take the minor in the first $t$ powers by Cauchy--Binet. After multiplication by the other two Vandermondes we have two $d$-subsets covering $[k]$. Keep the $t$ exclusive letters of each subset and distribute their shared letters to produce two $r$-subsets still covering $[k]$. This is possible since $t\le a\le r$ and $2r\ge k$. Apply Lemma~\ref{dp:coverlemma}. For the last assertion take $d=k-1,t=1,r=k-3$ when $k\ge6$. For $k=4,5$ use $r=k-2,a=2$. In this latter case the construction gives degree $k$ with all lower degrees zero, and projecting the four-degree truncation to the parity of $k$ removes the extra degree $k+1$. This projection preserves the span by Schur conjugation, which multiplies degree $l$ at weight $n$ by $(-1)^{n-l}$.
\end{proof}

\section{Four degrees}\label{dp:pfour}

\subsection{Separating the degrees}
For $j\le4$ we have
\begin{equation}\label{dp:split}
         V_n^j=\bigoplus_{l=1}^n P_l\cF_{l-j+1}.
\end{equation}
The inclusion from left to right and equality on projection to any one summand hold for all $j$. At $j=1,2$ use the least degree and conjugation. We also have
$P_l\cF_{l-1}=\cI_{l-1,l}$ for $l\ge2$ since projecting to the parity of $l$ kills the only possible earlier term. This proves the basis assertions for $j=1,2$ by Proposition~\ref{dp:lowest} and Lemma~\ref{dp:rect}.

For $j=4$ consider $l\ge6$. By Corollary~\ref{dp:laplace} the contribution of ranks at least $l-1$ belongs to $V_n^4$ in degree $l$ alone. For ranks $l-3,l-2$ the parity projection gives degrees $l-2,l$. The term of degree $l-2$ belongs to $\cI_{l-3,l-2}$, so the same corollary removes it. Now project to degrees through five, having already separated everything higher. In the Hall inner product let $u$ have degrees through four and let $v\in E_5$. Orthogonality of $u+v$ to the projected truncations says
\[
                   u+\operatorname{pr}_{\cF_2}v=0,
\]
since in the Schur basis only the rank-one rows omit degree five. Taking the inner product with $v$ gives $\|\operatorname{pr}_{\cF_2}v\|^2=0$, proving \eqref{dp:split}. For $j=3$, the construction with $a=1$ and parity gives $\cI_{l-1,l}$ in every degree $l\ge2$. For $l\ge4$ this removes the earlier term of a rank-$(l-2)$ truncation of parity $l$. Through degree three all rows apply.

\subsection{Restriction to a double letter}\label{dp:fourbasis}
Fix $d\ge2$ and put $k=d+3$. We determine the excess of $P_k\cF_d$ over $\cI_{d,k}$. For $B\in\cI_{d,d+1}$ put $H=\PP_{d+1}B$. With $Y$ of size $d-1$, write
\begin{equation}\label{dp:double}
 H(x,x,Y)=\Delta_d(x,Y)^2 f(x;Y).
\end{equation}
The representation by averages in Proposition~\ref{dp:lowest} proves divisibility, since each nonzero term must omit one of the two copies of $x$. Here $f$ is symmetric in $Y$, of degree $n-d^2-1$. Conversely, for every such $f$, set
\begin{equation}\label{dp:lift}
 H_f(z)=\frac12\sum_{i=1}^{d+1}\Delta_d(z_{\widehat i})^2
                g(z_i;z_{\widehat i}),\qquad
 g(x;Z)=f(x;Z-x).
\end{equation}
Use the expression for $f$ in $p_1(Y),\ldots,p_{d-1}(Y)$ and replace these by $p_m(Z)-x^m$. This gives \eqref{dp:double}.

The additional basis vectors in Theorem~\ref{dp:four} are $\PP_{d+1}^{-1}H_f$ for
\begin{equation}\label{dp:basis}
    f=x^u s_\gamma(Y),\qquad u+|\gamma|=n-d^2-1,\qquad
                  \ell(\gamma)\le d-1.
\end{equation}
Omit a vector precisely when $u\ge d-1$ and $\gamma_i-\gamma_{i+1}\ge2$ for every $1\le i<d-1$, padding $\gamma$ with zeros. These are representatives modulo
\begin{equation}\label{dp:disc}
            L(x;Y)=\prod_i(x-y_i)\Delta_{d-1}(Y)^2 .
\end{equation}
Indeed in lexicographic order with $x$ first, the omitted leading monomials are precisely those of $L$ times the Schur basis with powers of $x$. Multiplication by $L$ increases degree by $(d-1)^2$.

\subsection{The first nonzero order on fewer pairs}
On $s$ pairs $y_i+t_i,y_i$, write $\mathcal V_s(B)$ for evaluation at $p_m=\sum_i((y_i+t_i)^m-y_i^m)$. For any $B\in E_b$ with $H=\PP_b B$ we have
\begin{equation}\label{dp:interval}
 \mathcal V_s(B)=\frac1{b!}\sum_{\phi:[b]\to[s]}
  \int_{\prod_{i=1}^b[y_{\phi(i)},y_{\phi(i)}+t_{\phi(i)}]}
                   H(z_1,\ldots,z_b)\,dz_1\cdots dz_b .
\end{equation}
This is polynomial integration of $z^{m-1}$ for each $p_m/m$ followed by polarization. In particular the order-$b$ term reads off the values of $H$ on the lists of centres.

\begin{lemma}\label{dp:trace}
For $B,H,f$ as in \eqref{dp:double}, evaluation on at most $d-1$ pairs has order at least $d+3$. Its term of order $d+3$ on $d-1$ pairs vanishes exactly when $L$ divides $f$.
\end{lemma}
\begin{proof}
Take distinct centres. Every summand of the Vandermonde representation of $H$ contains a squared difference within a group assigned to one centre. For order exactly $d+3$ only the quadratic Taylor term can contribute. The $d$ letters in the determinant must have just one double and no other repetitions. Including the omitted letter leaves one triple or two doubles, with every other centre used once.

For a triple at $x$, write the increments there as $v_1,v_2,v_3$. The quadratic term is a multiple of $\sum_{i<h}(v_i-v_h)^2$, by the representation and symmetry. Put $v_1=v_2=0$ in \eqref{dp:double}. The multiplier is a nonzero rational function of the distinct centres times $f(x;x,Y')$, where $Y'$ lists all other centres. The integral gives the monomial with exponent five there and one elsewhere, with a nonzero numerical factor.

For doubles at $x,y$, the quadratic term is a linear combination of the two within-pair squares. Keeping the $x$ pair equal in \eqref{dp:double} shows that the coefficient of the $y$ square is a nonzero factor times $f(x;y,y,Y')$. Interchange $x,y$ for the other coefficient. The integral has exponents two and four, in the corresponding order, and one elsewhere. The integral of a squared difference over $[0,t]^2$ is $t^4/6$. Each exponent pattern identifies the term, and assignments differing by a permutation contribute equally. Thus $f$ must vanish when $x$ meets one of the $Y$ or when two of the $Y$ meet. Symmetry doubles the multiplicity in the second case, giving exactly \eqref{dp:disc}.
\end{proof}

Take $A\in\cF_d$ of the parity of $k$. It starts with $B=P_{d+1}A$, and every $B\in\cI_{d,d+1}$ occurs by Proposition~\ref{dp:lowest}. On $d-1$ pairs $A$ vanishes identically. Consequently the order-$k$ term of $P_k A$ is the negative of the order-$k$ term of $B$. On $E_k$ the kernel of this test is precisely $\cI_{d,k}$. Since $\cI_{d,k}\subset P_k\cF_d$, Lemma~\ref{dp:trace} computes the quotient. Summing the dimensions of the $\cI_{l-3,l}$, with the first index bounded below by one, gives $b_4(n)$. Equations \eqref{dp:split} and \eqref{dp:disc} now give \eqref{dp:fourformula}.

The proposed additional vectors belong to $V_n^4$ by \eqref{dp:split}. In a relation take the smallest index $d$, using Durfee size for the original family. For $d\ge2$, on $d-1$ pairs through order $d+3$ all original vectors of rank at least $d$ vanish, and Lemma~\ref{dp:trace} excludes the additional vectors of larger index. The same lemma proves independence of the additional vectors at $d$ under this test. Next test on $d$ pairs through order $d+3$ as in Lemma~\ref{dp:rect}. This removes the original vectors at $d$, and works also for $d=1$. This proves Theorem~\ref{dp:four}.

At depth three the same calculation uses $B$ of degree $d$ with polarization $\Delta_d^2 f$. A single double tests $f$ on a repeated letter, so the kernel consists of multiples of $\Delta_d^2$ in $f$. This gives the correction stated after Theorem~\ref{dp:four}.

\section{Bounds at arbitrary depth}\label{dp:pall}
\begin{proof}[Proof of Theorem~\ref{dp:all}]
For each degree $l$ set $r=\max(1,l-j+1)$. Filter the common truncation of $\cF_r$ of parity $l$ through $l$ by the first nonzero degree. Proposition~\ref{dp:lowest} gives
\[
        \dim P_l\cF_r\le
              \sum_{h\ge0:\,l-2h\ge r}\dim\cI_{r,l-2h}.
\]
For fixed $h$, summing over $l$ counts precisely the diagrams with at most $j-1-2h$ rows below the square. This proves the upper bound.

Let $t=j-3$, $d\ge t+4$, and $k=d+t$. Corollary~\ref{dp:laplace} with $r=d-2,a=t+2$ gives elements of $V_n^j$ supported in degree $k$ alone, with polarization
\[
       H=\Av_{D,T'}\Delta_d(D)^2\Delta_t(T')^2 g(D,T').
\]
Here $D,T'$ partition the $k$ letters and $g$ is separately symmetric of degree $n-d^2-t^2$. On at most $d-1$ pairs, \eqref{dp:interval} starts in order $k+2$ or later. To attain this order the $d$ letters must use $d-1$ distinct centres, with one double, and the $t$ letters must all use distinct centres among them.

Take the coefficient with one exponent four, $t$ exponents two and all remaining exponents one. The double in $D$ uses the centre of exponent four. Indeed its two integrations together with the squared difference use four powers already. The letters of $T'$ therefore use exactly the $t$ centres with exponent two. Call their list $Y$, and let $Z$ be the other $d-t$ letters of $D$, including the double. The coefficient equals
\[
        C(Y,Z)\, f(Y;Z),\qquad f(Y;Z)=g(Y\cup Z,Y),
\]
where $C$ is nonzero on lists with just this double. This follows by integrating the one squared difference as in Lemma~\ref{dp:trace}. Every assignment with the indicated pattern contributes the same factor.

Every separately symmetric $f$ is possible, by replacing $p_i(Z)$ with $p_i(D)-p_i(T')$. The kernel of these tests consists of the multiples of $\Delta_{d-t}(Z)^2$. Choose a homogeneous basis modulo that factor and take the corresponding elements. Their generating function at $d$ is the summand on the left of \eqref{dp:bounds}. To see independence together with $\cB_n^j$, proceed by increasing $d$ as in the proof of Theorem~\ref{dp:four}. Through order $k+2=d+j-1$ on $d-1$ pairs the original family at ranks at least $d$ vanishes. At both $d-1$ and $d$ pairs the new elements of larger index $e$ have order at least $e+t+2$. After the coefficient tests at $d-1$ pairs, use the original family on $d$ pairs. This proves the lower bound.
\end{proof}

For example, at $n=100$ and $j=5$, \eqref{dp:basecount} gives $6\,027\,285$ diagrams. The bounds in \eqref{dp:bounds} guarantee at least $345\,497$ and at most $1\,374\,973$ further dimensions.

\section{Depths below the square-root scale}\label{dp:psmall}
Let $P(N,d)=[q^N](q)_d^{-1}$, with negative weights giving zero. The contribution at $d$ to $b_{m+1}(n)$ is
\begin{equation}\label{dp:multi}
   \sum_{0\le u_1\le\cdots\le u_m\le d}
         P(n-d^2-w,d),\qquad w=\sum_i u_i .
\end{equation}
For $m=0$, summing over $d$ gives $G(n)$, by adding the staircase $2d-1,2d-3,\ldots,1$. Write $\gamma=\log(\varphi)/\kappa$.

\begin{lemma}\label{dp:ratio}
Uniformly for $1\le m=o(\sqrt n)$ one has
\[
   \frac{b_m(n)}{b_{m+1}(n)}\sim\frac{m}{c\sqrt n}.
\]
Consequently $v_j(n)\sim b_j(n)$ throughout $j=o(\sqrt n)$, and for $3\le j=o(\sqrt n)$,
\begin{equation}\label{dp:wider}
 e^{-O((j-3)^2/\sqrt n)}(1-o(1))
 \ \le\ \frac{v_j(n)-b_j(n)}{b_{j-2}(n)}
 \ \le\ 1+O(j^2/n).
\end{equation}
\end{lemma}
\begin{proof}
We record the estimates on restricted partitions used below. Romik \cite[Theorems 1--3, (5) and Lemma 2]{Rom} gives
\begin{align}
 G(n)&\sim C n^{-3/4}e^{2\kappa\sqrt n},\quad C>0,\notag\\
 \frac{P(n-d^2,d)}{G(n)}
   &\le C_1 n^{-1/4}\exp\left(-C_2\frac{(d-\gamma\sqrt n)^2}{\sqrt n}\right).
       \label{dp:tail}
\end{align}
For the second estimate use the gap-two formula (5) on compact subintervals of $0<d/\sqrt n<1$. Its exponent has a unique maximum with negative second derivative at $\gamma$. Lemma 2 there gives an exponential saving outside a sufficiently large compact subinterval. The constants in the gap-two specialization follow from $y_2=\varphi^{-2}$ and $\operatorname{Li}_2(\varphi^{-2})+\log^2\varphi=\pi^2/15$.

On a fixed small neighbourhood of $d/\sqrt n=\gamma$ the uniform Szekeres formula of \cite[Theorem 1]{Rom} reads
\[
     P(N,d)=(1+o(1))\,N^{-1}G_0(d/\sqrt N)
                           \exp\{\sqrt N H_0(d/\sqrt N)\}
\]
for $N=n-d^2-o(n)$, with positive smooth prefactor and smooth exponent. The derivative in $N$ of the exponent is $\alpha(d/\sqrt N)/\sqrt N$, where $\alpha(x)^2=\operatorname{Li}_2(1-e^{-x\alpha(x)})$. This follows by differentiating the displayed formula for $H$ in \cite{Rom}. At $N=n-d^2$, $d/\sqrt n=\gamma$, this derivative is $\kappa/\sqrt n$. The second derivative is $O(n^{-3/2})$ there and throughout the neighbourhood. In particular, if $d/\sqrt n\to\gamma$ and $N=n-d^2-o(n)$, uniformly for $0\le a\le d$,
\begin{equation}\label{dp:local}
    P(N-a,d)/P(N,d)=(1+o(1))e^{-\kappa a/\sqrt n}.
\end{equation}

In \eqref{dp:multi} the number of lists per $d$ is at most $\binom{\lfloor\sqrt n\rfloor+m}{m}=\exp(o(\sqrt n))$. By monotonicity of $P$ and \eqref{dp:tail}, the part outside any fixed neighbourhood of $\gamma$ is exponentially small compared with $G(n)$. Hence we can restrict to a shrinking neighbourhood, chosen slowly enough to retain a relative error $o(1)$ for both $m$ and $m-1$.

Mark one entry of a list of size $m$, counting its positions separately. Deleting it gives a list of size $m-1$, leaving weight $N=n-d^2-\sum u_i$. Its total contribution to $m b_{m+1}$ after reinsertion is
\[
       \sum_{a=0}^d(1+\#\{i:u_i=a\})P(N-a,d).
\]
By \eqref{dp:local} the unweighted sum is asymptotic to $c\sqrt n\,P(N,d)$ and the multiplicity correction is at most $m P(N,d)$. This proves the ratio. The upper estimates now follow by summing a geometric bound in Theorem~\ref{dp:all}.

For the lower estimate take $m=j-3$. The positive part of the lower sum in \eqref{dp:bounds} at $d$ is \eqref{dp:multi} with upper endpoint $d-m$ and an extra weight $m^2$ subtracted from $N$. Under the Szekeres formula this shift costs at most a factor $\exp(O(m^2/\sqrt n))(1+o(1))$ in the central range. To shorten the lists' alphabet, replace $d$ by $d-1$ in the upper endpoint alone, then repeat. At each step lists using the endpoint contribute at most the preceding size-$(m-1)$ sum by deleting one occurrence, hence at most $O(m/\sqrt n)$ of the current sum by the same marked-entry calculation. This gives the claimed cost. The negative term in \eqref{dp:bounds} subtracts a further $(d-m)(d-m-1)$ in weight. On the central range this is at least a fixed positive fraction of $n$. Even subtracting a sufficiently small fixed fraction costs an exponential factor by the positive derivative bound for the exponent. The other $d$ may be discarded since each difference is nonnegative. This proves \eqref{dp:wider}.
\end{proof}

\subsection{The correction at the fourth-root scale}
Let $\sigma^2$ be the variance constant of \cite[Theorem 3]{Rom} for gap two, so that $1/\sigma^2=-K_2''(\gamma)$ in that notation. Define
\[
   A=\frac{e^{-\kappa\gamma}}c,\qquad
   \mu=\frac1c\int_0^\gamma u e^{-\kappa u}\,du,\qquad
   \Xi=A+\frac\kappa2-\frac{\kappa\mu^2}2-A\gamma\mu+\sigma^2 A^2.
\]
\begin{proposition}\label{dp:critical}
Uniformly for $m=j-1=O(n^{1/4})$,
\[
 v_j(n)\sim b_j(n)\sim
      G(n)\frac{(c\sqrt n)^m}{m!}
               \exp\left(\frac{\Xi m^2}{2\sqrt n}\right).
\]
For $3\le j=O(n^{1/4})$ the left side of \eqref{dp:wider} can be replaced by
$(1-o(1))\exp(-(\kappa+A)(j-3)^2/\sqrt n)$.
\end{proposition}
\begin{proof}
Take any sequence with $m/n^{1/4}\to\rho<\infty$. Set $x=(d-\gamma\sqrt n)/n^{1/4}$ and $v=w/n^{3/4}$. For bounded $x$, apply the local gap-two formula to $n-w$ and $d$. Equivalently, in \eqref{dp:tail} use the Gaussian local limit of \cite[Theorem 3]{Rom} and expand $G(n-w)$. Uniformly over the lists,
\[
 \frac{P(n-d^2-w,d)}{G(n)}
 =\frac{1+o(1)}{n^{1/4}\sqrt{2\pi\sigma^2}}e^{-\kappa w/\sqrt n}
     \exp\left(-\frac{\kappa v^2}4-
             \frac{(x+\gamma v/2)^2}{2\sigma^2}\right).
\]
The sum of the weights $e^{-\kappa w/\sqrt n}$ in \eqref{dp:multi} is
\begin{align*}
 Z_m(d)&=\prod_{i=1}^m\frac{1-e^{-\kappa(d+i)/\sqrt n}}
                                    {1-e^{-\kappa i/\sqrt n}}\\
  &=\frac{(c\sqrt n)^m}{m!}
       \exp\left(A\rho x+(A+\kappa/2)\rho^2/2+o(1)\right).
\end{align*}
Indeed the log numerator has linear term $A(x/n^{1/4}+i/\sqrt n)$ and the log denominator after removal of its leading factor has linear term $-\kappa i/(2\sqrt n)$. The squared errors sum to $o(1)$.

Under the normalized weights, $v$ converges in probability to $\mu\rho$. To see this, replace $\kappa$ in the product by $\kappa-s/n^{1/4}$, holding $\gamma$ fixed, and take the ratio. This is the moment generating function of $v$. The same expansion is uniform for this substitution, and only $\big(\int_0^\gamma e^{-\kappa u}\,du\big)^m$ changes by a nonvanishing amount in relative terms. The ratio tends to $e^{s\mu\rho}$.

For the tails use \eqref{dp:tail} at $n-w$ and $G(n-w)/G(n)\le C e^{-\kappa w/\sqrt n}$. The shift of the centre in units of $n^{1/4}$ is bounded. Monotonicity for $x<0$ and the concavity of the log numerator for $x\ge0$ give $Z_m(d)m!/(c\sqrt n)^m\le C\exp(C|x|)$. Thus a Gaussian times this bound dominates the Riemann sums. On integration in $x$, tilting a normal density of mean $-\gamma\mu\rho/2$ by $e^{A\rho x}$ yields precisely the stated $\Xi$.

For the lower bound in Theorem~\ref{dp:all}, now use $m=j-3$. The additional shift $m^2$ changes the first exponential by a factor tending to $e^{-\kappa\rho^2}$ and leaves the Gaussian limit unchanged. Replacing $d$ by $d-m$ in $Z_m$ gives the factor $e^{-A\rho^2}$. The subtracted and excluded ranges are negligible as before. This also proves Theorem~\ref{dp:small} by taking $\rho=0$ and applying Lemma~\ref{dp:ratio}.
\end{proof}

\section{The fraction of the full dimension}\label{dp:plarge}
\begin{proof}[Proof of Theorem~\ref{dp:large}]
Choose a partition of $n$ uniformly and denote its length by $\ell$ and Durfee size by $d$. For every $h\ge1$,
\begin{equation}\label{dp:sand}
 \Pr(\ell\le d+j-1)
   \ \le\ \frac{v_j(n)}{p(n)}
   \ \le\ \Pr(\ell\le h+j-1)+\Pr(d>h).
\end{equation}
The lower bound is Lemma~\ref{dp:rect}. In the upper bound, rows of rank at most $h$ use only columns of length at most $h+j-1$. Count each remaining row once.

We have $d/a_n\to\log2$ in probability. For completeness let $q=e^{-1/a_n}$ and assign a partition $\lambda$ probability $(q)_\infty q^{|\lambda|}$. The weights for consecutive squares $h,h+1$ have ratio
\[
            \frac{q^{2h+1}}{(1-q^{h+1})^2}.
\]
This decreases in $h$ and tends at $h/a_n\to u>0$ to $(e^u-1)^{-2}$. Comparing the products of ratios from distance $\epsilon a_n/2$ to distance $\epsilon a_n$ on each side of $a_n\log2$ and summing geometric tails gives an exponential bound in $a_n$ outside that window. Conditioning on weight $n$ costs $\exp(o(a_n))$ since
$\log(q)_\infty\sim-\pi^2a_n/6$ by integration of $\log(1-e^{-x})$, and $\log p(n)\sim\pi^2a_n/3$ by Hardy--Ramanujan \cite[(1)]{Rom}.

By Erd\H os and Lehner \cite{EL}, $\ell/a_n-\log a_n$ has limiting distribution function $F(x)=e^{-e^{-x}}$. Convergence is uniform by continuity. In \eqref{dp:sand} bound $d$ from below by $a_n(\log 2-\epsilon)$ off an event of probability $o(1)$ and take $h=\lceil a_n(\log2+\epsilon)\rceil$. Uniform continuity followed by $\epsilon\to0$ gives the result. For a fixed $\theta$ the same estimates put all earlier depths below $\theta$ up to any fixed distance in the scaled variable to the left of $F^{-1}(\theta)$, and put the first integer past the corresponding right endpoint above it. This argument requires no nesting of the spaces.
\end{proof}

\medskip
\noindent\textbf{Question.} Does \eqref{dp:split} hold at every depth? This would give nesting and reduce the finite dimension problem to the ranks on individual cycle counts.

\end{document}